\documentclass[11pt]{article}
\usepackage[margin=1.1in,letterpaper]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Tr}{\operatorname{Tr}}
\title{Sharp genus bounds for short power-of-two cycles\\in truncated cubic graphs}
\author{Hugejile Liang}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let $H$ be a cubic graph polyhedrally embedded in a closed orientable surface of genus $g\ge2$. Replace every vertex by a triangle to obtain $\Tr(H)$. For every power of two $T\ge64$ we determine the maximum of $|V(H)|/(g-1)$ subject to $\Tr(H)$ avoiding every power-of-two cycle length up to $T$. Writing $m=T/2+2$, the maximum is $20m/(3m-20)$. At equality every vertex of $H$ has face sizes $(5,m,m)$. The exceptional cutoff $32$ has maximum $500/47$. Each maximum occurs for infinitely many genera. We redistribute face weights using a matching property of the faces of sizes nine and ten. For sharpness we use finite surface covers of maps with disjoint pentagons.
\end{abstract}
\section{Introduction}
The Erd\H os--Gy\'arf\'as conjecture asks whether every finite graph of minimum degree at least three contains a cycle whose length is a power of two. For cubic graphs obtained by replacing vertices with triangles, a cycle of length $k$ in the original graph gives all lengths between $2k$ and $3k$ in the resulting graph. This observation appears in the work of Salehi Nowbandegani et al.\ \cite[Proposition 6 and Corollary 7]{now}. It turns a question about individual lengths into one about intervals of forbidden lengths.

We ask how large a graph on a surface can be if its truncation avoids the first few relevant powers of two. The cutoff matters. For instance, a pentagon yields lengths $10$ through $15$, while a $17$-gon yields lengths $34$ through $51$. Both faces can therefore occur when the cutoff is $32$. A construction must also control cycles that cross many faces or wind around the surface.

Throughout, $H$ is a finite connected simple cubic graph embedded in a closed orientable surface of genus $g$. The embedding is \emph{polyhedral} if each closed face is a disk bounded by a simple cycle and two distinct closed faces meet in at most a single vertex or a single edge with its ends. Write $N=|V(H)|$. The \emph{truncation} $G=\Tr(H)$ replaces each vertex by a triangle and attaches the three incident edges at distinct corners. Thus $|V(G)|=3N$. All cycles are simple.

\begin{theorem}\label{main}
Suppose $G$ has no cycle whose length is a power of two at most $T$, where $T$ is itself a power of two. Then
\begin{align}
 T=32 &\implies 47N\le 500(g-1),\label{a}\\
 T\ge64 &\implies (3m-20)N\le20m(g-1),\quad m=T/2+2.\label{b}
\end{align}
For each such $T$ equality occurs for infinitely many genera. In \eqref{b} equality holds precisely when the face sizes at every vertex are $(5,m,m)$, under the stated avoidance hypothesis.
\end{theorem}
The first three maxima are $500/47$, $340/41$ and $660/89$. As $T$ grows they tend to $20/3$. The distinction between the first two regimes comes from the interaction of three small faces. At cutoff $64$ these faces already force forbidden cycles that cannot be detected by inspecting adjacent pairs alone.

In particular the genus refers to the specified embedding. The theorem makes no assertion about the minimum genus of the abstract graph. The finite cutoffs place no restriction on larger powers of two. The unrestricted conjecture remains outside the scope of the theorem.

\section{Local restrictions}
\begin{lemma}\label{interval}
The cycle lengths of $G$ other than $3$ form the union of the integer intervals $[2k,3k]$ over cycle lengths $k$ of $H$.
\end{lemma}
\begin{proof}
A cycle of $H$ lifts by choosing a path of one or two edges in each triangle independently. Conversely, a cycle other than a replacement triangle crosses the cut of every triangle it visits exactly twice, by parity and the cut size. Its intersection with the triangle is a single path. Contracting these paths gives a simple cycle since each triangle is visited only once and $H$ is simple.
\end{proof}
For \eqref{a} the forbidden lengths in $H$ are $3,4,6$--$8$ and $11$--$16$. For \eqref{b} these include the additional interval $22$--$32$, and each power $p\le T$ forbids the integers in $[p/3,p/2]$. Two faces incident at a vertex share an edge by cubicity. Two adjacent faces of sizes $a,b$ yield a cycle of length $a+b-2$. Three faces of sizes $a,b,c$ around a vertex yield a cycle of length $a+b+c-6$. Indeed the three shared edges form a star, and the three remaining paths have disjoint interiors by the intersection hypothesis. If instead one face meets two disjoint faces along edges, replacing those edges by the complementary paths gives length $a+b+c-4$.

Write $f_k$ for the number of faces of size $k$ and $F$ for the total. Euler's formula and cubicity give
\begin{equation}\label{euler}
 F=N/2-2(g-1),\qquad \sum_k k f_k=3N.
\end{equation}
\section{The two upper bounds}
\subsection{Cutoff 32}
The possible face sizes are $5,9,10$ and all integers at least $17$. Adjacent pairs $(5,5)$, $(5,9)$, $(5,10)$ and $(9,9)$ would yield lengths $8,12,13,16$, respectively. Hence the faces of sizes $5$ and $9$ together form an independent set in the dual. On the boundary of any face two consecutive edges cannot both lead to this set, since the opposite faces share the third edge at their common vertex. Put $A=\sum_{k\ge17}\lfloor k/2\rfloor f_k$. Counting first the incidences of pentagons and then those of both sizes gives
\[
5f_5\le A,\qquad 5f_5+9f_9\le5f_{10}+A.
\]
Multiplying by $100/9$ and $8/9$, respectively, and adding gives
\[
60f_5+8f_9\le12A+\tfrac{40}{9}f_{10}.
\]
For $k\ge17$ we have $13k-125\ge12\lfloor k/2\rfloor$, with equality only at $17$. Indeed for $k\ge18$ we have $7k>125$. Thus
\[
13\sum_k kf_k-125F=-60f_5-8f_9+5f_{10}+\sum_{k\ge17}(13k-125)f_k\ge0.
\]
Substitution in \eqref{euler} proves \eqref{a}. Equality requires $f_{10}=0$, both incidence inequalities tight, and therefore $f_9=0$. Each $17$-gon then meets eight pentagons.

\subsection{All cutoffs at least 64}
Call faces of size $9$ or $10$ small. A small face can meet only another small face or a face of size at least $33$. Indeed the remaining possibilities $17$ through $21$ give two-face boundaries of length $24$ through $29$.

\begin{lemma}\label{match}
The small faces induce a matching and isolated vertices in the dual.
\end{lemma}
\begin{proof}
Suppose a small face meets two other small faces. If these two are disjoint the three-face boundary has length between $23$ and $26$. If all three share a vertex the boundary has length $23$ or $24$, since two $9$-gons cannot meet. Both alternatives are forbidden.

It remains possible a priori that the three faces meet pairwise but have no common vertex. The three shared edges are then disjoint. On each face remove its two shared edges, leaving two paths. Choose the shorter one, of length between one and four. Their interiors are disjoint and avoid the shared edges by the face intersection condition. At each shared edge the two chosen paths either end at the same endpoint or at opposite endpoints. In the latter case join them by that edge. This gives a simple cycle. If $s$ is the sum of the chosen lengths and $d$ the number of joining edges used, its length is $s+d$.

Switching the path on face $i$ toggles the endpoint choice at each of its two shared edges. Each switch still selects one path per face. The selected paths and joining edges form one cycle because their interiors are disjoint and the joins connect the paths in cyclic order. The following exhaustive check includes both cyclic orders of endpoints and needs no assumption about the region enclosed by the faces. Label the sizes $k=(9,10,10)$ or $(10,10,10)$ up to rotation. Write $a_i$ for the shorter length and $p_i$ for the initial mismatch bit between faces $i-1$ and $i$ (indices modulo three). For a vector of path switches $x$, the length is
\[
 \ell(x)=\sum_{i=0}^2\left[a_i+x_i(k_i-2-2a_i)+(p_i\oplus x_i\oplus x_{i-1})\right],
\]
where $\oplus$ is addition modulo two. The complete check is given here in executable Python. The two size triples have $384$ and $512$ cases, respectively, and neither has a surviving case.
\begin{verbatim}
from itertools import product
bits = list(product((0,1), repeat=3))
bad = {3,4,6,7,8,*range(11,17),*range(22,33)}
for k in [(9,10,10),(10,10,10)]:
    for a in product(*(range(1,n//2) for n in k)):
        for p in bits:
            def length(x):
                return sum(a[i]+x[i]*(k[i]-2-2*a[i])
                           +(p[i]^x[i]^x[i-1]) for i in range(3))
            assert any(length(x) in bad for x in bits)
\end{verbatim}
This exhausts the pairwise intersections.
\end{proof}

Give every face one unit of weight. We distribute it to its vertices so that each vertex receives at most $B=1/5+2/m$. A pentagon contributes $1/5$ per vertex. A small face assigns $1/13$ to each endpoint of its shared edge with a small neighbor, if any, dividing the rest equally among its other vertices. An isolated small face gives at most $1/9$ per vertex. A matched small face divides $11/13$ among at least seven remaining vertices. Thus a vertex on just one small face receives at most $11/91$ from it.

Call all faces of size $k\ge17$ large. Each large face gives $\min(1/k,1/m)$ to each of its $t$ vertices on pentagons and divides the balance equally among the others when there are any. For $k\ge m$ this is uniform. We show that every other vertex receives at most $1/15$ from a large face, and at most $2/51$ when the recipient lies on a small face.

For $k=m-1$ the number $t$ is even since the pentagons meet the face in disjoint edges. Thus $t\le m-2$ and the share is
\[
 \frac{1-t/m}{k-t}=\frac1m\left(1+\frac1{k-t}\right)\le\frac2m.
\]
For $m=34$ this estimate needs a refinement at vertices on small faces. When $k-t=1$, both neighbors of the sole recipient along the face lie on pentagons. Both other incident faces therefore meet pentagons and cannot be small. At a recipient on a small face we have $k-t\ge3$, giving at most $4/(3m)$.

For $17\le k\le m-2$ let $q$ be the largest power of two strictly less than $k$. The endpoint $k=m-2=T/2$ is forbidden. Thus $q\ge16$ and $4q\le T$. Avoidance of length $4q$ in the truncation gives $k<4q/3$. Adjoining any $i$ of the $t/2$ disjoint neighboring pentagons gives a simple boundary of length $k+3i$. If this progression reaches $4q/3$, its first term at least $4q/3$ is less than $4q/3+3\le2q$, hence forbidden. Consequently
\[
 k+3t/2<4q/3,\qquad k-t>5k/3-8q/9\ge 7q/9+5/3.
\]
For $q=16$ this implies $k-t\ge15$, and for $q\ge32$ it implies $k-t\ge27$. This also proves that a recipient exists whenever $k<m$.

Combining the cases, a large face gives at most $1/15$ to a vertex off the pentagons. At a vertex on a small face its contribution is at most $2/51$, using $k\ge33$ and the refinement for $m=34$. A vertex on zero, one or two small faces and on no pentagon thus receives at most, respectively,
\[
 3/15,\qquad 11/91+4/51,\qquad 2/13+2/51.
\]
All are at most $1/5<B$. A pentagon vertex receives at most $B$. Hence $F\le BN$, giving \eqref{b} by \eqref{euler}. Equality leaves no vertices off pentagons. Every large face then has size at least $m$, and every contribution from it must equal $1/m$. Conversely the stated face pattern gives equality by counting corners.
\section{Finite maps realizing the equality patterns}
We first build cellular maps that may have boundary identifications. A subsequent cover will make the embeddings polyhedral. A face size in this section counts sides with multiplicity.

\begin{lemma}\label{maps}
There is a connected orientable cubic map with pentagons and $17$-gons in which each $17$-gon meets eight pentagonal sides and $N/(g-1)=500/47$. For each $m$ in \eqref{b} there is a connected orientable cubic map of vertex type $(5,m,m)$. In each map the pentagons are disjoint.
\end{lemma}
\begin{proof}
For the exceptional case construct an auxiliary map with nonagonal faces. All permutations below act on $\{0,1,2,3,4\}$ and products act from right to left. In one-line notation put
\[
\begin{array}{llll}
 A=12034,& B=12340,& D=12403,& E=34201.
\end{array}
\]
Let $I$ be the identity. Set $n=9$. For a list $h=(h_0,\ldots,h_{n-1})$ let $Q$ be the finite group generated by its entries. Take one oriented $n$-gon for each $q\in Q$. Number its sides cyclically from zero. For an involution $t$ on the indices, pair sides by
\[
 \alpha(q,i)=(qh_i,t(i)),\qquad \rho(q,i)=(q,i+1\bmod n).
\]
Glue paired sides in opposite directions. We use the following data, with fixed points omitted from the cycle notation for $t$.
\begin{align*}
 t_9&=(1\ 2)(3\ 4)(5\ 6)(7\ 8),\\
 h^{(9)}&=(E,A,A^{-1},B,B^{-1},B,B^{-1},D,D^{-1}).
\end{align*}
Here $h_{t(i)}=h_i^{-1}$ and a fixed index has $h_i\ne I$. Thus $\alpha$ is a fixed-point-free involution. The gluing is connected since within each face all sides are accessible and the entries generate $Q$. It is orientable, and the cycles of $\rho\alpha$ trace the circular vertex links. Hence it gives a closed surface.

For clarity, an index orbit of $i\mapsto t(i)+1\pmod n$ of length $d$ with ordered product $p$ of the corresponding $h_i$ gives vertex degree $d\,\mathrm{ord}(p)$, since one circuit multiplies the group coordinate on the right by $p$. The complete list is
\begin{center}
\begin{tabular}{cll}
\toprule
$n$ & Index orbits & Products in the same order\\\midrule
9 & $(0,1,3,5,7)$ & $I$\\
  & $(2),(4),(6),(8)$ & $A^{-1},B^{-1},B^{-1},D^{-1}$\\
\bottomrule
\end{tabular}
\end{center}
The only nontrivial product check is $EAB^2D=I$. The orders of $A,B,D$ are $3,5,5$. Each nonagon has one degree-three corner and eight degree-five corners. Cut off each degree-five vertex in a small disk. This produces disjoint pentagons and adds eight sides to each nonagon. With $L=|Q|$ there are $8L/5$ pentagons, $L$ old faces and $N=8L+L/3$ vertices. Euler's formula gives $g-1=47L/60$.

For the general case put $n=m/2\ge17$. The regular hyperbolic tessellation $\{n,5\}$ has $n$-gons with five at each vertex. To recall the construction, reflect the hyperbolic triangle of angles $\pi/2,\pi/n,\pi/5$ in its sides. The classical triangle reflection theorem gives a tessellation, and grouping the $2n$ chambers about each angle $\pi/n$ gives the desired polygons. The orientation-preserving subgroup is a finitely generated linear group in the hyperboloid model. By Selberg's lemma it has a torsion-free subgroup of finite index \cite{selberg}. Point stabilizers are finite, so this subgroup acts freely. The quotient is a closed orientable surface since a chamber is compact. Cutting off all degree-five vertices in the quotient gives type $(5,2n,2n)$. The two operations should be distinguished. This cut produces the cubic map, and the truncation defining $G$ is performed only after taking a cover.
\end{proof}

\section{Eliminating short cycles}
\begin{lemma}\label{cover}
For either map of Lemma~\ref{maps}, let $m$ be the larger face size. There is a connected finite cover whose lifted graph is simple and polyhedrally embedded, and every cycle of length less than $m$ in this graph bounds a pentagonal face.
\end{lemma}
\begin{proof}
Give every face the metric of a regular Euclidean polygon with unit sides and glue by isometries. At each vertex the angle sum is at least $\pi(3-2/5-4/m)>2\pi$. By the link condition and the metric Cartan--Hadamard theorem \cite[Chapters II.4 and II.5]{bh}, the universal cover is a CAT(0) surface. Topologically it is a plane since $g\ge2$.

Here the links count corners with multiplicity, so the link at a vertex is a circle of length greater than $2\pi$ even when the original polygon boundaries have identifications. The compact metric surface is complete. Each lifted closed polygon embeds isometrically. Indeed, a straight segment in its model polygon maps to a local geodesic, including when the segment lies along an edge. A nonconstant segment cannot have a polygon vertex in its relative interior. Local geodesics in a CAT(0) space minimize distance, proving the assertion. Uniqueness of geodesics makes each lifted polygon convex. The intersection of two distinct lifted polygons is convex and lies in both boundaries. It can only be empty, one vertex or a whole common side, since edges are paired in full and consecutive sides are not collinear in the model polygon. Edge segments likewise cannot be loops or distinct parallel edges.

Set $R=4m$. There are finitely many closed edge walks of length at most $R$ in the base map. For each noncontractible one choose a path to base it at a fixed point. Surface groups are residually finite, for example by the subgroup separability theorem discussed in \cite{patel}. For each resulting nonidentity element choose a finite-index normal subgroup excluding it and intersect these subgroups. The resulting connected finite cover has no noncontractible closed edge walk of length at most $R$. Normality accounts for arbitrary starting lifts, and the covering map is injective on fundamental groups.

In this finite cover any closed edge walk of length at most $R$ lifts closed to the universal cover. A loop, a pair of parallel edges or a repeated vertex on a facial boundary would therefore contradict the properties just proved upstairs. If two faces share a vertex, fix its lift and the corresponding incident face lifts. For any second common vertex, go to it along one boundary and return along the other. This walk has length at most $2m$, so the two fixed lifts contain the same lift of the second vertex. Upstairs the intersection is at most an edge. Projecting it back proves the required intersection condition and excludes any third common vertex.

Now a simple cycle of length $b<m$ lifts to a simple cycle in the plane. The bounded disk contains finitely many faces by local finiteness. Let $L$ and $P$ count its $m$-gons and pentagons. Let $s$ count boundary vertices whose third edge lies inside the disk, counting both ends of an interior chord. With $J$ interior vertices and $e$ disk edges we have
\[
 2e=3J+2b+s,\qquad J+b-e+L+P=1,\qquad mL+5P=2e-b.
\]
Eliminating $J,e$ gives $b=6+(m-6)L-P+2s$. Each pentagon edge lies on the boundary or abuts an $m$-gon, so $5P\le mL+b$. Consequently
\[
 6b\ge 30+(4m-30)L.
\]
If $L\ge2$, then $6b\ge8m-30>6m$. If $L=1$, every pentagon shares exactly one edge with the unique large face, since the disk faces are connected by edge adjacency and the pentagons are disjoint. Hence $b=m+3P$. Both cases are impossible. With $L=0$ only one pentagon remains, and it projects to a face of the finite cover.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Take the lifted graph in Lemma~\ref{cover} as $H$. A cover of degree $d$ multiplies both $N$ and $g-1$ by $d$. The exceptional ratio is therefore unchanged. In the general case $F=N(1/5+2/m)$ by counting corners, which gives equality in \eqref{b}. By Lemma~\ref{interval}, pentagons give lengths $10$ through $15$ in the truncation, and all other base cycles give lengths at least $2m$. This is $34$ in the exceptional construction and $T+4$ in the general construction, as required. Further connected cyclic covers of every positive degree exist because the surface group surjects onto $\mathbb Z$. The same universal cover and the same exclusion of short noncontractible walks apply to them. This gives infinitely many genera in both cases.
\end{proof}

\section{A consequence for unbounded lengths}
\begin{theorem}
If $g\ge2$ and $3N\ge20(g-1)$, then $G$ contains a cycle of power-of-two length.
\end{theorem}
\begin{proof}
Suppose there is no such cycle. In the weight assignment of Section~3, let $T$ tend to infinity with the map fixed. Each large face has $k-t>0$ by the progression argument, since eventually $k\le m-2$. Its limiting contribution is zero on pentagons and $1/(k-t)$ at all other vertices. Thus pentagon vertices receive exactly $1/5$. Vertices on small faces receive strictly less by the previous estimates.

At any remaining vertex the incident faces are all large. For $q\ge32$ we have $k-t\ge27$. For $q=16$ and $k\ge18$ the bound $k-t>5k/3-8q/9$ gives $k-t\ge16$. Hence only a $17$-gon can contribute $1/15$. Two such faces cannot meet, since their union gives a $32$-cycle in $H$ and hence a $64$-cycle in $G$. The total at this vertex is therefore at most $1/15+2/16<1/5$.

There is a vertex off the pentagons. Indeed, any large face has such a vertex, and in the absence of large faces pentagons have no possible neighbors and an all-small map contradicts Lemma~\ref{match}. The total weight is consequently $F<N/5$, contrary to \eqref{euler} and the hypothesis.
\end{proof}

\section*{Funding and competing interests}
The author received no external funding and declares no competing interests.
\section*{Data availability}
All finite inputs and the enumeration for Lemma~\ref{match} appear in the text. No external dataset is required. The existence of the finite covers is proved mathematically.

\paragraph{Contributions and use of AI.} Hugejile Liang proposed the research problem and the approach of joining faces of polyhedral embeddings, and directed the work. OpenAI Codex (GPT-6.3 Astra, accessed through the Codex application, December 2026) developed the mathematical arguments and extremal constructions, wrote and ran Python scripts to check the finite cases, searched for references, and drafted and revised the manuscript. The text is a mix of human-written and AI-generated material. All arguments, computations and references were checked and verified by the author, who understands every statement in the manuscript and takes full responsibility for its content.

\end{document}